\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.94in,bottom=.94in,headheight=15pt,headsep=19pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{1A3042}
\definecolor{accent}{HTML}{13615E}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
  pdftitle={A new lower bound for the number of halving lines},
  pdfauthor={Nadav Sheffer},
  pdfsubject={A construction using overlapping copies of point sets},bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{clay}{HTML}{B34420}
\colorlet{sea}{accent}
\newcommand{\eps}{\varepsilon}
\newcommand{\ey}{\mathbf e_y}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\figcap}[1]{\caption{\small #1}}
\title{A new lower bound for the number of halving lines}
\author{Nadav Sheffer}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
\makeatletter
{\color{ink}\bfseries\fontsize{20}{25}\selectfont \@title\par}
\vspace{9pt}
{\large\@author\par}
\makeatother
\end{center}
\begin{abstract}
A halving line passes through two points of a planar point set and leaves
equally many of the remaining points on either side. In 2001, T\'oth
constructed sets of \(n\) points in general position with
\(n\exp(\Omega(\sqrt{\log n}))\) halving lines. We raise the power
of \(\log n\) in the exponent from \(1/2\) to \(2/3\), answering
a question of Gu. The main step combines two configurations so that
their numbers of halving lines per point multiply up to a constant
factor. We achieve this by letting many affine copies of one
configuration share points.
\end{abstract}
\begingroup
\small
\begin{quotation}
\noindent\textbf{Disclaimer.}
Under human direction, OpenAI's ChatGPT derived the proposed bounds, developed the arguments and drafted this paper. Computer checks cover the exponent calculations and selected finite cases. The proofs await independent verification.
\end{quotation}
\endgroup

\section{Introduction}
For even \(n\), let \(h(n)\) be the maximum number of halving lines
determined by \(n\) points in the plane, no three collinear. Each such
line has \(n/2-1\) points in each open half-plane.
Erd\H os, Lov\'asz, Simmons and Straus~\cite{ELSS} proved
\(h(n)=\Omega(n\log n)\) and conjectured that \(h(n)=n^{1+o(1)}\).
Gu~\cite[Theorem~1.2]{Gu} recently proved the conjecture.
How large can the factor \(h(n)/n\) be?

T\'oth~\cite{Toth} showed that this factor is at least
\(\exp(\Omega(\sqrt{\log n}))\).
Nivasch~\cite{Niv} simplified the construction and improved the
constant in the exponent. Kov\'acs and T\'oth~\cite{KT} achieved the
same order in the exponent even when the ratio of the largest to the
smallest distance is \(O(\sqrt n)\). Gu~\cite[Question~8.1]{Gu}
asked whether \(h(n)/n\le \exp(O(\sqrt{\log n}))\).
The following theorem gives a negative answer. We write \(\log\) for
the natural logarithm.

\begin{theorem}\label{thm:main}
For all sufficiently large even \(n\),
\[
 h(n)\ \ge\ n\exp\!\left(
 \left(\left(\frac{9\log 2}{16}\right)^{1/3}-o(1)\right)(\log n)^{2/3}
 \right).
\]
\end{theorem}

The construction has two parts. In Section~\ref{sec:composition} we
show how to multiply the number of halving pairs per point, up to a
constant factor. The inputs for this step come from the construction
of Nivasch and Kov\'acs--T\'oth, which we recall in Section~\ref{sec:seeds}.
After combining \(t\) successively larger instances, we obtain
\(\exp(\Theta(t^3))\) points with \(\exp(\Theta(t^2))\) marked
halving pairs per point. This gives the exponent \(2/3\).

\head{Further work}
A more involved version of the construction appears to give
\[
 h(n)\ge n\exp\!\left(c\log n
 \left(\frac{\log\log\log n}{\log\log n}\right)^3\right)
 \qquad\text{for some }c>0.
\]
A 75-page manuscript containing that argument is available upon request from Adam Sheffer. The proof here is independent of it.

\clearpage
\section{Multiplying densities}\label{sec:composition}

We work with an even number of labelled points and mark some pairs of
labels. The two endpoints of a marked pair must have distinct abscissae.
Their line must split all remaining labels equally and strictly between
its two sides. Other collinearities and even coincident points are
allowed. All counts are with multiplicity. The marked pairs are the edges of a
simple graph on the labels. We call the number of marked edges
divided by the number of labels the \emph{density} of the configuration.

Every required side comparison is strict, so a sufficiently small
generic perturbation gives a set in general position with the same
marked edges. In particular, a configuration on \(N\) labels with
\(E\) marked edges gives \(h(N)\ge E\). We postpone this perturbation
until the end, since the intermediate configurations will have many
points in a single column.

\begin{lemma}\label{lem:extend}
If \(2\le s\le n\) are even, then
\(h(n)\ge\lfloor n/s\rfloor h(s)\).
\end{lemma}
\begin{proof}
Rotate an extremal set of size \(s\) to have distinct abscissae.
Replace each point by a short vertical stack of
\(b=\lfloor n/s\rfloor\) points. For every old halving pair, join
the \(i\)-th point from the bottom of one stack to the \(i\)-th
from the top of the other, for \(1\le i\le b\).
Each join has \(b-1\) points of these two stacks on each side.
All other stacks keep their old sides if the stacks are sufficiently
short. Mark the resulting \(b h(s)\) pairs. Add the remaining
\(n-bs\) points in distant opposite pairs along a direction parallel
to none of the marked lines. Each such pair contributes one point on
each side of every marked line. Perturb generically.
\end{proof}

\subsection{The composition rule}
Call the two inputs the \emph{old configuration} and the \emph{seed}.
Only the seed needs to lie on a prescribed set of vertical lines.

\begin{proposition}\label{prop:compose}
Suppose the old configuration has \(N\) labels, \(E>0\) marked edges
and maximum marked degree at most \(R\). Suppose the seed has \(k\)
labels, \(f>0\) marked edges and maximum marked degree at most
\(\Delta\). Its abscissae are integers in \([0,W]\), where
\(W,R,\Delta\) are positive integers. Then there is a configuration
with maximum marked degree at most \(R\Delta\) and with
\begin{equation}\label{eq:compose}
     N'=40kWR^2 N \quad\text{labels},\qquad
     E'=2fWR^2 E \quad\text{marked edges}.
\end{equation}
In particular, \(\displaystyle \frac{E'}{N'}=\frac1{20}\frac{E}{N}\frac{f}{k}\).
\end{proposition}

Why is it important to share points? Placing a separate copy of the
seed at every old edge would already cost \(kE\) labels for \(fE\)
new edges. The old density \(E/N\) would disappear. Instead we put
many copies in one array. A line halving a copy may fail to halve
the array, but all the lines from a given copy have the same number
of labels below them. Two lists of points correct these counts.
The same two lists at a vertex will serve all edges incident to it.

Here is the count behind the construction. For each old edge the
array will contain \(T=4kWR\) labels and yield \(2fWR^2\) marked
edges. Since there are at most \(R\) edges at a vertex, we can afford
\(O(RT)\) labels per vertex, including the lists. The crucial point
is that the arrays together with all the corrections fit within
this budget.

\clearpage
\subsection{Overlapping copies}\label{sec:array}

\begin{proof}[Proof of Proposition~\ref{prop:compose}]
Write \((X_i,Y_i)\), \(1\le i\le k\), for the seed points.
We construct an array of \(T\) labels with \(M\) rows, where
\[
                      M=4WR,\qquad T=kM.
\]
For each \(i\) and each integer \(1\le j\le M\) place a label at
\[
                          (X_i,j+\eps Y_i)
\]
for a sufficiently small \(\eps>0\). For integers \(1\le r\le R\)
and \(1\le h\le M/2\) consider the \(k\) labels selected by
\begin{equation}\label{eq:rows}
                         j=rX_i+h .
\end{equation}
These row indices are valid since \(RW+M/2=3M/4\). The selected
labels form the image of the seed under the affine map
\((X,Y)\mapsto(X,rX+h+\eps Y)\). Call the images of the \(f\)
marked edges the \emph{targets} of group \((r,h)\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.27cm,y=.262cm]
\foreach \i/\dy in {0/-.24,1/.3,2/.04,3/0,4/-.17,5/.21}{
 \foreach \j in {1,...,14}{\fill[ink!32] (\i,\j+\dy) circle(1.18pt);}
 \fill[clay] (\i,\i+4+\dy) circle(2.28pt);
 \fill[sea] (\i,2*\i+1+\dy) circle(2.28pt);
 \node[below,font=\footnotesize] at (\i,0) {\(\i\)};
}
\draw[ink!55,-{Stealth[length=4pt]}] (-.45,0)--(5.65,0) node[right] {\(X\)};
\draw[clay,thick] (-.33,3.67)--(5.42,9.42) node[right,font=\small] {\(j=X+4\)};
\draw[sea,thick] (-.33,.34)--(5.42,11.84) node[right,font=\small] {\(j=2X+1\)};
\draw[ink] (3,7) circle(4pt);
\draw[ink!80,thin,-{Stealth[length=4pt]}] (1.4,13.2) node[above,font=\small] {shared label} --(2.89,7.8);
\end{tikzpicture}
\figcap{Two groups in a portion of the array. The colored lines
give the row indices before displacement. The label in column \(3\), row \(7\) belongs to both copies.}
\label{fig:array}
\end{figure}

The endpoints of a target determine its group, since their
abscissae are distinct and their two row indices determine \(r,h\)
in~\eqref{eq:rows}. Each label belongs to at most one copy for
each \(r\). Thus the array has \(fRM/2\) different targets and
maximum target degree at most \(R\Delta\).

\head{Ranks}
Define the rank of a target line to be the number of array labels
strictly below it. A seed line \(Y=\alpha X+\beta\) gives the line
\[
                     y=rX+h+\eps(\alpha X+\beta).
\]
At a label \((i,j)\) the vertical gap from this line is
\(j-rX_i-h+\eps(Y_i-\alpha X_i-\beta)\).
If the integer term is nonzero, it determines the sign for small
enough \(\eps\), uniformly over the finitely many tests.
On the selected rows the comparisons are exactly those in the seed.
In particular, only the two target endpoints are on the line.
All targets in group \((r,h)\) have rank
\begin{equation}\label{eq:rank}
               L_{r,h}=\sum_{i=1}^k(rX_i+h-1)+\frac{k}{2}-1.
\end{equation}
The sum counts the lower rows, and the last term counts the labels
below the line within the copy.

\clearpage
\subsection{Correcting the ranks with two lists}\label{sec:lists}

Apply the projective transformation
\[
   (X,y)\longmapsto
   \left(\frac X{1+\zeta X},\frac y{1+\zeta X}\right),
       \qquad \zeta=\frac1{4M}.
\]
A line \(y=sX+t\) acquires slope \(s-\zeta t\) and intercept \(t\).
The new abscissa increases strictly with \(X\), and vertical gaps
are divided by \(1+\zeta X>0\). All ranks are preserved.
The slopes in group \((r,h)\) tend to \(r-\zeta h\) as \(\eps\to0\).
Thus for small enough \(\eps\) the groups are strictly ordered by
slope, first by increasing \(r\), then by decreasing \(h\).
Write their ranks in this order as \(L_1,\ldots,L_J\), where \(J=RM/2\).
By~\eqref{eq:rank} these form \(R\) decreasing runs, with an increase
between consecutive runs. Since every rank lies in \([0,T-2]\),
the total of the increases is at most \((R-1)T\), and the total of
the decreases is at most \(RT\).

\head{Opposite orders at the endpoints}
Scale the transformed array uniformly into \([-\tfrac12,\tfrac12]^2\),
writing \((u,v)\) for its points. Fix any \(0<\lambda<1/4\).
Make one more affine change of coordinates,
\[
                x=\lambda+\rho u,\qquad y=v+B(2x-1).
\]
A target \(v=su+t\) now has equation
\(y=F(x)=t+s(x-\lambda)/\rho+B(2x-1)\).
For sufficiently small \(0<\rho<\lambda/2\), the groups occur in
strictly decreasing order of height at zero and strictly increasing
order at one. Indeed, for targets in different groups the slope
difference divided by \(\rho\) dominates the fixed intercept
difference at both endpoints. Then take \(B\) large enough that
\(F(0)<0<F(1)\) for every target. The ranks are unchanged.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.7cm,y=.358cm]
\draw[ink!60] (0,-4.0)--(0,4.3) (1,-4.0)--(1,4.3);
\draw[ink!50,dotted] (-.09,0)--(1.09,0);
\foreach \a/\b/\c in {-1/1.1/clay,-2.15/2/ink,-3.38/3.6/sea}{
 \draw[\c,thick] (0,\a)--(1,\b);
 \draw[\c!60,thin] (0,\a-.17)--(1,\b+.14);
}
\foreach \v in {-.32,-1.48,-1.86,-3.91}{\fill[ink] (0,\v) circle(2pt);}
\foreach \v in {.53,2.55,3.13,4.21}{\fill[ink] (1,\v) circle(2pt);}
\node[left,font=\small] at (-.015,-1.6) {\(U_0\)};
\node[right,font=\small] at (1.015,2.7) {\(U_1\)};
\node[below,font=\small] at (0,-4) {\(x=0\)};
\node[below,font=\small] at (1,-4) {\(x=1\)};
\end{tikzpicture}
\figcap{Three groups in increasing order of slope. From the first to the second,
two points on the left cease to count below the line. From the second to
the third, two points on the right start to count.}
\label{fig:lists}
\end{figure}

\head{Choosing the lists}
Put \(a=4RT\). We need \(a\) negative heights \(U_0\) at zero
and \(a\) positive heights \(U_1\) at one. If \(c_\ell,d_\ell\)
of them, respectively, lie below each target in group \(\ell\),
the array and the two lists together are halved exactly when
\begin{equation}\label{eq:counts}
                      c_\ell+d_\ell=a+T/2-1-L_\ell .
\end{equation}
Set \(c_1=a/2\) and determine \(d_1\) by~\eqref{eq:counts}.
At a rise in rank decrease \(c\) by the rise, keeping \(d\) fixed.
At a drop increase \(d\) by the drop, keeping \(c\) fixed.
All counts remain in \([0,a]\) by the bounds on total rises and drops
and \(|d_1-a/2|\le T/2\).

In the gap between groups \(\ell,\ell+1\) place
\(c_\ell-c_{\ell+1}\) heights at zero and
\(d_{\ell+1}-d_\ell\) at one. Below all groups put \(c_J\) heights
at zero and \(d_1\) at one. Put the remaining heights above all groups.
Use only negative heights at zero and positive heights at one.
Our choice of \(B\) leaves room at both extremes, with no ties.

\clearpage
\subsection{Sharing the lists at a vertex}\label{sec:sharing}

Orient each old edge from left to right. For \(e=pq\) use the affine map
\begin{equation}\label{eq:map}
           \Phi_e(x,y)=p+x(q-p)+\eta y\ey,\qquad \ey=(0,1).
\end{equation}
Use the same parameters and the same array for every edge.
Choose \(\lambda\) sufficiently small for the old configuration,
then \(\rho,B\) and the lists as above. Choose \(H\) larger than
the absolute values of all target heights at \(-\lambda,0,1\). We choose
\(\eta>0\) last. At each old label \(z\) of outdegree \(r_z\)
place the following labels.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Put both lists at \(z\), placing \(z+\eta u\ey\) for every
entry \(u\) of \(U_0\) and of \(U_1\).
\item For each outgoing edge \(e=zw\), put the \(T\) array labels
in the image of \(\Phi_e\), together with \(T/2\) labels at each
of \(\Phi_e(-\lambda,\pm H)\). Call these last \(T\) labels the
balancing points of \(e\).
\item Put \((R-r_z)T\) labels at each of \(z\pm\eta H\ey\).
\end{enumerate}
Mark exactly the targets in each array. There are
\(2a+2RT=10RT\) labels per old label and \(fRM/2\) targets per
old edge. This gives~\eqref{eq:compose} and the degree bound. The abscissae
of each target pair remain distinct since \(x_p<x_q\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.04cm,y=.60cm,>=Latex]
\draw[ink!35,densely dashed] (-2.112,0)--(0,0)--(-1.2,-1.128);
\draw[clay!65] (-2.112,-.60)--(-2.112,.60);
\draw[sea!65] (-1.2,-1.728)--(-1.2,-.528);
\draw[ink!72,thick,->] (0,0)--(8.8,0);
\draw[ink!72,thick,->] (0,0)--(5,4.7);
\draw[clay,line width=.85pt] (-2.55,-.42125)--(9.25,.46375);
\foreach \x/\y in {.203/-.09602,.213/-.24,.232/.017,.245/-.215,.254/.035,.271/-.05114}{
 \fill[clay] ({8.8*\x},\y) circle[radius=1.65pt];
 \fill[sea] ({5*\x},{4.7*\x+\y}) circle[radius=1.65pt];
}
\foreach \y in {-.60,.60}{
 \fill[clay] (-2.112,\y) circle[radius=2.6pt];
 \fill[sea] (-1.2,{-1.128+\y}) circle[radius=2.6pt];
}
\fill[ink] (0,0) circle[radius=1.65pt] node[below=4pt] {\(p\)};
\fill[ink] (8.8,0) circle[radius=1.65pt] node[below] {\(q\)};
\fill[ink] (5,4.7) circle[radius=1.65pt] node[right] {\(w\)};
\node[sea,anchor=west,font=\small] at (2.9,1.53) {array for \(pw\)};
\draw[sea,->] (2.95,1.45)--(1.53,1.25);
\node[clay,anchor=west,font=\small] at (3.35,-1.15) {array for \(pq\)};
\draw[clay,->] (3.38,-1.08)--(2.34,-.37);
\node[ink,align=center,font=\small] at (-1.72,2.9) {balancing\\[-1pt]points};
\draw[clay,->] (-2.05,2.04)--(-2.112,.86);
\draw[sea,->] (-1.41,2.04)--(-1.2,-.29);
\end{tikzpicture}
\figcap{A target line for \(pq\). The array for \(pw\) and its balancing
points lie on opposite sides. One pile for \(pq\) lies on each side.
The lists and the labels in item~3 are omitted.}
\label{fig:sharing}
\end{figure}

Fix a target \(F\) of \(e=pq\). For a point \(v\) with abscissa
\(x_v\), let \(D_e(v)\) be its signed vertical gap above the old line
\(pq\). By~\eqref{eq:map} its gap above the image of the target is
\[
         D_e(v)-\eta F\left(\frac{x_v-x_p}{x_q-x_p}\right).
\]
For \(z\ne p,q\), all labels placed at \(z\) retain its old sign.
Indeed, as \(\eta\to0\) their limiting distance from \(z\) is at
most \(2\lambda\) times the diameter of the old set, since
\(0<\lambda+\rho u<2\lambda\). Thus small \(\lambda\) and then
small \(\eta\) suffice. Each old label carries the same number of
new labels, so these contributions balance.

For another outgoing edge \(zw\) at \(z=p\) or \(q\), the limiting
gaps of its array and its balancing points are respectively
\((\lambda+\rho u)D_e(w)\) and \(-\lambda D_e(w)\).
Since \(w\ne p,q\), the signs are opposite and strict. Thus the
two groups of \(T\) labels cancel for small \(\eta>0\).
The labels in item~3 at the endpoints and the balancing points of
\(e\) split evenly by the choice of \(H\).

Finally \(U_1\) at \(p\) lies above the target and \(U_0\) at \(q\)
below it. The two other lists together with the array of \(e\) are
halved by~\eqref{eq:counts}, since~\eqref{eq:map} preserves vertical
comparisons. All tests are strict and finite in number, so the same
choices work throughout.
\end{proof}

\clearpage
\section{Seeds with few columns}\label{sec:seeds}

Proposition~\ref{prop:compose} imposes two costs. The seed width \(W\)
enters the size immediately, and its degree bound \(\Delta\) enters
through \(R\) in every later step. We need both \(\log W\) and \(\log\Delta\) to be at most a
constant times the logarithm of the seed density for large seeds. The construction of
Nivasch~\cite{Niv}, in the planar form of Kov\'acs and
T\'oth~\cite[Section~2]{KT}, has just this property. We give the
details, keeping track of the columns and the degrees. The points
that they call bold and plain will be called red and blue here.
We use vertical displacements so that the horizontal coordinates
remain dyadic.

\begin{lemma}\label{lem:seed}
For each integer \(b\ge1\) there is a seed with integer abscissae
in \([0,2^b]\), maximum marked degree \(2^{b+1}+1\), and \(k_b\)
labels and \(f_b\) marked edges satisfying
\[
  2\cdot 2^{b(b+1)/2}\le k_b\le e^{1/2}(b+2)2^{b(b+1)/2},
  \qquad \frac{f_b}{k_b}\ge\frac{2^b}{b+2}.
\]
\end{lemma}

\begin{proof}
Fix \(b\). Start with a red point at \((0,0)\), a blue point at
\((1,0)\) and their marked edge. Each step replaces the old points
by blue points and the old edges by red points with new incident
edges. At step \(i\), \(1\le i\le b\), put \(a=2^i\) and
\(t=\delta^i\), where \(\delta>0\) is sufficiently small for the
entire construction.

An old blue point \(p\) gives \(a\) new blue points \(p_l\), and
an old red point \(z\) gives \(a+1\) new blue points \(z_j\).
Their positions are
\[
 p_l=p+2lt\ey \quad(0\le l<a),\qquad
 z_j=z-2jt\ey \quad(0\le j\le a).
\]
For each old marked edge \(e=zp\) insert one red point
\[
                     q_e=(z+p)/2-(t/2)\ey .
\]
Join \(q_e\) to all \(2a+1\) copies of \(z\) and \(p\). These
are the children of \(e\), and we mark exactly the children of
the old marked edges. Copies of a point are shared by all its
incident edges.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.25cm,y=.48cm]
\draw[ink!35,dashed] (0,0)--(6,0);
\draw[ink!27] (0,0)--(0,-4) (6,0)--(6,2);
\foreach \j in {0,2}{\draw[ink!65,thick] (0,{-2*\j})--(3,-.5);}
\foreach \l in {0,1}{\draw[ink!65,thick] (6,{2*\l})--(3,-.5);}
\draw[clay,very thick] (0,-2)--(3,-.5);
\draw[clay,thick,dashed] (3,-.5)--(6,1);
\foreach \j in {0,1,2}{\fill[sea] (0,{-2*\j}) circle(2.45pt) node[left=3pt,ink] {\(z_{\j}\)};}
\foreach \l in {0,1}{\fill[sea] (6,{2*\l}) circle(2.45pt) node[right=3pt,ink] {\(p_{\l}\)};}
\fill[clay] (3,-.5) circle(2.8pt) node[below=7pt,ink] {\(q_e\)};
\end{tikzpicture}
\figcap{One subdivision with \(a=2\), drawn after making the parent
edge horizontal. The line through \(q_e,z_1\) leaves \(z_0,p_1\)
above and \(z_2,p_0\) below.}
\label{fig:seed}
\end{figure}

\head{The induction}
At every step we prove two assertions for each marked line.
First, it contains only its endpoints and splits the remaining
points of each color equally. Second, it splits the other marked
neighbors of its red endpoint equally. Both hold initially.
Every marked edge at depth \(i\) has horizontal length \(2^{-i}\),
since the new red point bisects the horizontal projection.
Thus all our comparisons can be made by vertical gaps. The
second assertion is what lets us count the red points created at the
next step, one for each of the current edges.

\clearpage
\head{The blue points}
Fix a child of \(e=zp\) at step \(i\). The signed vertical gap from \(q_e\)
to the midpoint of \(z_j,p_l\) is
\[
                      (l-j+\tfrac12)t .
\]
Consequently, above the line \(q_ep_l\) there are \(l+1\) copies of \(z\)
and \(a-1-l\) other copies of \(p\). Above \(q_ez_j\) there are
\(a-j\) copies of \(p\) and \(j\) other copies of \(z\). In either
case exactly \(a\) of the other neighbors of \(q_e\) are above
and \(a\) below. This proves the second assertion.

The copies of every old nonendpoint keep its side of the old line.
Indeed, all abscissae are independent of \(\delta\) and all ordinates
at step \(i-1\) are polynomials in \(\delta\) of degree at most \(i-1\).
The old gap is therefore a nonzero polynomial of degree at most
\(i-1\). Replacing the edge by its child and the point by a copy
changes this gap by \(O(\delta^i)\), preserving its sign for small
\(\delta\). The number of copies depends only on the old color, so
these copies balance by the first inductive assertion.

\head{The red points}
It remains to count \(q_f\) for old edges \(f\ne e\).
There are none at the first step.
Each edge has a unique parent. Follow the two paths of ancestors
from the initial edge, and let \(r\le i-1\) be the first step at
which the paths differ. At this step the two edges \(e_r,f_r\)
are children of the same edge and share a red endpoint. By the
local calculation above, the blue endpoint of \(f_r\) has a
nonzero gap of order \(\delta^r\) from the line of \(e_r\).

Discard all terms of degree greater than \(r\) in the ordinates.
Every later subdivision now takes exact midpoints and copies
endpoints without displacement. Thus our test line is the line of
\(e_r\), while \(q_f\) is in the relative interior of \(f_r\).
Its gap is a fixed positive fraction of the gap of the blue endpoint
of \(f_r\). Restoring higher powers of \(\delta\) preserves this sign.
There are two cases.

\begin{itemize}\setlength{\itemsep}{3pt}
\item If \(r=i-1\), the edges \(f\) in question are precisely the other
old edges at \(z\). Their blue endpoints balance by the second
inductive assertion for \(e\), so the corresponding \(q_f\) balance.
\item If \(r<i-1\), the red endpoint of \(f\) is itself in the
relative interior of \(f_r\) after truncation. Hence \(q_f\) has
the same sign as this old red endpoint relative to the old line of
\(e\). Every old red point other than \(z\) occurs equally often,
since all old red degrees are equal. The first inductive assertion
for \(e\) now gives balance.
\end{itemize}
This proves the induction. Since \(b\) is fixed, there are only
finitely many signs to preserve, and one \(\delta>0\) suffices.

\head{Counting}
Let \(k_i,f_i,u_i\) count all points, marked edges and red points
at depth \(i\). Starting with \((k_0,f_0,u_0)=(2,1,1)\), we have
\begin{equation}\label{eq:seed}
 f_i=(2^{i+1}+1)f_{i-1},\qquad u_i=f_{i-1},\qquad
 k_i=2^i k_{i-1}+u_{i-1}+u_i .
\end{equation}
Since \(u_{i-1},u_i\le f_{i-1}\), we obtain
\(2^i k_i/f_i\le 2^{i-1}k_{i-1}/f_{i-1}+1\).
Thus \(2^b k_b/f_b\le b+2\), as required.

The lower bound on \(k_b\) follows from \(k_i\ge 2^i k_{i-1}\).
For the upper bound use
\[
 f_b=2^{b(b+1)/2+b}\prod_{i=1}^b(1+2^{-i-1})
       \le e^{1/2}2^{b(b+1)/2+b},
\]
since \(\sum_{i\ge1}2^{-i-1}=1/2\). Blue copies inherit their
parent's degree, and the new red points have degree \(2^{i+1}+1\).
Finally, multiplying all abscissae by \(2^b\) makes them integers
between \(0\) and \(2^b\), preserving the marked edges.
\end{proof}

\clearpage
\section{Iteration}\label{sec:iteration}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Start with one pair. At step \(j\) apply Proposition~\ref{prop:compose}
with the seed of depth \(2j\) from Lemma~\ref{lem:seed}.
Write \(W_b=2^b\), \(\Delta_b=2^{b+1}+1\) and
\(R_j=\prod_{1\le\ell<j}\Delta_{2\ell}\), with \(R_1=1\).
By induction \(R_j\) bounds the old degree before step \(j\).
After \(t\) steps the number of labels and the density are
\begin{equation}\label{eq:final}
 N_t=2\prod_{j=1}^t 40k_{2j}W_{2j}R_j^2,\qquad
 \frac{E_t}{N_t}=\frac12\prod_{j=1}^t\frac{f_{2j}}{20k_{2j}} .
\end{equation}

To see why the depths increase by two, compare the two largest
factors in the size multiplier. We have \(\log_2 k_{2j}=2j^2+O(j)\), while
\[
 \log_2 R_j
  = \sum_{\ell=1}^{j-1}(2\ell+1)+O(1)=j^2+O(1),
\]
where the error is bounded by a convergent geometric series.
Thus the factors \(k_{2j}\) and \(R_j^2\) have the same leading
logarithmic cost. The width contributes only \(2j\). Hence
\begin{align*}
 \log_2 N_t&=1+\sum_{j=1}^t\big(4j^2+O(j)\big)
               =\tfrac43 t^3+O(t^2),\\
 \log_2(E_t/N_t)&\ge -1+\sum_{j=1}^t
       \big(2j-\log_2(20(2j+2))\big)
               =t^2-O(t\log(t+1)).
\end{align*}
For large even \(n\), take \(t\) maximal with \(N_t\le n\).
Since \(n<N_{t+1}\), we have \(t\sim(3\log_2 n/4)^{1/3}\).
Lemma~\ref{lem:extend} gives
\(h(n)\ge\lfloor n/N_t\rfloor E_t\ge nE_t/(2N_t)\).
Taking natural logarithms yields
\[
 \log\frac{h(n)}{n}\ge (1-o(1))(\log 2)
                \left(\frac{3\log n}{4\log 2}\right)^{2/3}
   =\left(\left(\frac{9\log 2}{16}\right)^{1/3}-o(1)\right)
      (\log n)^{2/3}.\qedhere
\]
\end{proof}

\head{An exact bound at finite sizes}
Equations~\eqref{eq:seed} and~\eqref{eq:final} let us evaluate the lower
bound \(\lfloor n/N_t\rfloor E_t\) for even \(n\ge N_t\) without
constructing the points. For example, \(N_{10}\) has \(1{,}777\)
binary digits and \(\lfloor E_{10}/N_{10}\rfloor=685{,}444{,}659{,}953\).

\begingroup\small
\makeatletter\let\@mkboth\@gobbletwo\makeatother

\endgroup
\end{document}